\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.26in,textheight=9.04in,headheight=14pt,headsep=15pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{RGB}{17,66,81}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Coloring disjoint bases and the Borsuk number of a matroid},pdfauthor={Ryan Goodfellow}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\KG}{\mathrm{KG}}
\newcommand{\symd}{\mathbin{\triangle}}
\newcommand{\us}{\char`\_}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\numberwithin{equation}{section}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\normalfont\small\itshape Coloring disjoint bases and the Borsuk number of a matroid\hfil\upshape\thepage}
\let\@evenhead\@oddhead}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Coloring disjoint bases and the\\[4pt] Borsuk number of a matroid\par}
\vspace{5pt}
{\normalsize Contributed by \href{https://orcid.org/0000-0001-7420-6659}{Ryan Goodfellow}\par}
\end{center}
\begin{abstract}
We prove Conjecture~7.1 of L\'opez-Campos, Meunier and Ram\'irez Alfons\'in. If a finite matroid $M$ has $n$ elements, $c$ connected components and at least two bases, its Borsuk number $f(M)$ is at most $n-c+1$. Here $f(M)$ is the smallest number of parts in a partition of the bases into sets of smaller diameter, with distance measured by symmetric difference. A short proof of the bound uses only matroid union and an elementary coloring argument. We also determine $f(M)$ exactly. It is $2+g_1-g_2$, where $g_1$ and $g_2$ are the two largest values of $|F|-2r(F)$ on distinct cyclic flats of $M$, with ties retained. For a direct sum the Borsuk number is the minimum of those of the summands, answering Question~7.2 negatively. The formula follows from a coloring theorem. For a prime power $q\ge2$, the fewest colors needed to color the bases of a positive-rank matroid so that no $q$ pairwise disjoint bases have the same color is $1+\ceil{\lambda/(q-1)}$, where $\lambda$ is the minimum size of a set of elements meeting every union of $q$ pairwise disjoint bases.
\end{abstract}

\section{Introduction}\label{sec:intro}

In 1933 Borsuk~\cite{Bor} asked whether every bounded set of positive diameter in $\mathbb R^d$ can be partitioned into at most $d+1$ parts of smaller diameter. Sixty years later Kahn and Kalai~\cite{KK} showed that the answer is no if $d$ is large. L\'opez-Campos, Meunier and Ram\'irez Alfons\'in~\cite{LMR} recently studied the question for the base polytopes of matroids, where it becomes a purely combinatorial question about bases. In this paper we show that the answer is yes for every base polytope with at least two vertices, and we determine the smallest possible number of parts.

We first recall the definitions. All matroids in this paper are finite. They may have loops, coloops and parallel elements, and we refer to Oxley~\cite{Ox} for the basic theory. Let $M$ be a matroid with rank function $r$. The distance between two bases $U$ and $V$ of $M$ is the size $|U\symd V|$ of their symmetric difference, and the diameter of a set of bases is the largest distance between two of its members. The \emph{Borsuk number} $f(M)$ is the smallest number of parts in a partition of the bases of $M$ such that every part has smaller diameter than the set of all bases. If $M$ has only one basis, then there is no such partition and we put $f(M)=\infty$. Let $n$ be the number of elements of $M$ and $c$ the number of its connected components, where every loop and every coloop is a component of its own. The base polytope of $M$ is the convex hull of the incidence vectors of its bases. The squared Euclidean distance between two such vectors is $|U\symd V|$. The polytope has dimension $n-c$, and the smallest number of parts of smaller diameter into which it can be partitioned is again $f(M)$ by~\cite[Section~2.1]{LMR}. For this reason $M$ is said to have the \emph{Borsuk property} if $f(M)\le n-c+1$.

L\'opez-Campos, Meunier and Ram\'irez Alfons\'in proved that a matroid with at least two bases has the Borsuk property if its rank is at most two, or if the matroid or its dual has two disjoint bases~\cite[Theorems~1.1 and~1.2]{LMR}. They conjectured that every matroid with at least two bases has this property~\cite[Conjecture~7.1]{LMR}. For direct sums they showed that $f(M\oplus M')\le\min\{f(M),f(M')\}$ for all matroids $M$ and $M'$~\cite[Proposition~4.2]{LMR}. They believe that equality always holds~\cite[Section~4.1.2]{LMR}, and they ask whether the inequality can be strict~\cite[Question~7.2]{LMR}. We prove the conjecture and show that equality always holds.

\newpage
We start with an observation from~\cite[Lemma~4.5]{LMR}. If $M$ has two distinct disjoint bases, two bases are at maximum distance exactly when they are disjoint. Thus $f(M)$ is the fewest colors needed to give disjoint bases different colors. We first consider the analogous problem for $q$ pairwise disjoint bases.

\subsection{Coloring disjoint bases}

Let $N$ be a matroid of positive rank and let $q\ge2$ be an integer. We call a set of $q$ pairwise disjoint bases of $N$ a \emph{packing}, and we call the union of these bases the \emph{support} of the packing. Let $\KG^q(N)$ be the hypergraph whose vertices are the bases of $N$ and whose edges are the packings. A coloring may leave colors unused. A coloring of the bases is \emph{proper} if no packing is monochromatic, and the chromatic number $\chi(\KG^q(N))$ is the smallest number of colors in a proper coloring. If $N$ is the uniform matroid $U_{R,n}$, whose bases are the $R$-element subsets of an $n$-element set, then $\KG^q(N)$ is the Kneser hypergraph of these subsets.

Let $\lambda_q(N)$ be the minimum size of a set meeting the support of every packing. It is zero if no packing exists. Divide a minimum such set into $\ceil{\lambda_q(N)/(q-1)}$ blocks of at most $q-1$ elements. We color every basis by the first block that it meets, and we use one additional color for the bases that do not meet any block. Disjoint bases meet a block in different elements, so at most $q-1$ pairwise disjoint bases can have the color of a given block. Every packing meets some block, so it cannot be monochromatic in the additional color either. For $q=2$ this is the coloring in L\'opez Campos~\cite[Lemma~8 and Remark~7(b), pp.~75--76]{LC} with $k=1$. Our first theorem states that this number of colors is best possible if $q$ is a prime power.

\begin{theorem}\label{thm:main}
Let $q\ge2$ be a prime power and let $N$ be a matroid of positive rank. Then
\[
 \chi(\KG^q(N))=1+\ceil{\frac{\lambda_q(N)}{q-1}}.
\]
\end{theorem}

Lemma~\ref{lem:slack} computes $\lambda_q(N)$ from the sizes and ranks of flats. For $U_{R,n}$ with $n\ge qR$, deleting $n-qR+1$ elements is necessary and sufficient to destroy all packings. In this case the formula gives $\ceil{(n-q(R-1))/(q-1)}$. For $q=2$ this is Lov\'asz's solution of Kneser's conjecture~\cite{Lov}. Alon, Frankl and Lov\'asz~\cite{AFL} proved the uniform formula for all $q\ge2$. We do not know whether Theorem~\ref{thm:main} holds for every $q$ in general.

\subsection{The Borsuk number}\label{sec:introborsuk}

A flat $F$ of $M$ is called \emph{cyclic} if it is a union of circuits or, equivalently, if the restriction $M|F$ has no coloops. We define the score of a cyclic flat $F$ to be
\[
                     g(F)=|F|-2r(F),
\]
and list these scores as $g_1\ge g_2\ge\cdots$, counting one term per cyclic flat even when scores tie. In Section~\ref{sec:formula} we show that a matroid with at least two bases has at least two cyclic flats.

\begin{theorem}\label{thm:diameter}
Let $M$ be a matroid with $n$ elements, $c$ connected components and at least two bases, and let $g_1\ge g_2$ be the two largest scores of its cyclic flats. Then
\[
                   f(M)=2+g_1-g_2\le n-c+1 .
\]
Moreover, $f(M\oplus M')=\min\{f(M),f(M')\}$ for all matroids $M$ and $M'$.
\end{theorem}

The inequality proves Conjecture~7.1 of~\cite{LMR}, and the last statement gives a negative answer to Question~7.2. Readers interested only in the conjecture can go directly to Section~\ref{sec:diameter}. Lemma~\ref{lem:split} and Section~\ref{sec:bound} give a short proof using matroid union and an elementary coloring. To determine $f(M)$ exactly we use Theorem~\ref{thm:main} with $q=2$, whose proof is topological.

The question about direct sums is related to Hedetniemi's conjecture, as explained in~\cite[Section~7]{LMR}. If $M$ and $M'$ have positive rank, then the graph $\KG^2(M\oplus M')$ is the categorical product of $\KG^2(M)$ and $\KG^2(M')$. Hedetniemi conjectured that the chromatic number of a categorical product of two graphs is the minimum of their chromatic numbers, and Shitov~\cite{Shi} found counterexamples. It follows from our results that
\[
 \chi(\KG^2(M\oplus M'))=\min\{\chi(\KG^2(M)),\chi(\KG^2(M'))\}
\]
for all matroids $M$ and $M'$ of positive rank. If both matroids have two disjoint bases, this is the last statement of Theorem~\ref{thm:diameter}. Otherwise one of the two graphs has no edges, and then the product has no edges either, so both sides are equal to one. This answers a question of L\'opez Campos~\cite[Question~4, p.~91]{LC} for matroids of positive rank. If $M$ has rank zero, then $\KG^2(M\oplus M')$, defined in the same way, need not be the categorical product, and the formula can fail. For example, if $M$ consists of a single loop, then $\KG^2(M)$ is a single vertex, whereas $\KG^2(M\oplus U_{1,2})$ consists of two adjacent vertices and has chromatic number two.

Two earlier product theorems distinguish the topological bounds relevant here. Simonyi and Zsb\'an~\cite[Theorem~2]{SZ} proved a minimum formula for the coindex of the box complex of a graph product. Daneshpajouh, Karasev and Volovikov~\cite[Corollaries~4.3--4.4]{DKV} proved one for the homological index. In particular, the chromatic product equality follows whenever the homological bound is sharp for both factors. We show in Section~\ref{sec:lower} why this applies to disjoint-base graphs with an edge. Hajiabolhassan and Meunier~\cite[p.~8, items (3) and (4)]{HM} obtained chromatic product equalities for, among others, truncations of partition matroids and spanning trees of certain dense graphs. Our proof for direct sums in Section~\ref{sec:diameter} uses additivity of scores on cyclic flats.

\subsection{Related work}

L\'opez Campos~\cite[Conjecture~4, p.~90]{LC} formulated the remaining connected case of the conjecture, in which every two bases intersect and every two bases of the dual intersect. The reduction to that case follows from~\cite[Theorem~1.1 and Corollary~4.3]{LMR}. The thesis already predicts the equality for direct sums~\cite[p.~72, after Proposition~8]{LC} and asks for a general lower bound on $\chi(\KG^2(N))$~\cite[Problem~1, p.~91]{LC}.

Several cases of Theorem~\ref{thm:main} follow from earlier work even for arbitrary integers $q\ge2$. Consider a truncation of a partition matroid. After removing loops, its bases are the $R$-element sets that take at most $s_i$ elements from each class $P_i$ of a partition, where $1\le s_i\le |P_i|$. Assume a packing exists, since otherwise one color suffices. Write $m=\sum_i |P_i|$ and
\[
 D=\max_{\sum_{i\in I}s_i\le R-1}\ \sum_{i\in I} (|P_i|-qs_i),
\]
allowing $I=\varnothing$. This is precisely the maximum in~\eqref{eq:def}. In a set of rank less than $R$, a class represented fewer than $s_i$ times contributes at most zero to size minus $q$ times rank. A class represented at least $s_i$ times can be filled without increasing the rank.

Alishahi and Hajiabolhassan~\cite[Lemma~4 of the preprint]{AH} already give the upper bound $\ceil{(m-D-q(R-1))/(q-1)}$ for every $q$. Their parameter $M_{q,\pi}$ equals $qR-1+D$ when the maximum is taken over subsets of classes, including the empty choice. After discarding classes of zero gain, each remaining class costs $qs_i$ and contributes $|P_i|-qs_i$. They proved equality for $q=2$ with arbitrary capacities and for all $q$ if $|P_i|\le 2s_i$ for every $i$~\cite[Theorems~2--3 of the preprint]{AH}.

Azarpendar and Jafari~\cite[Theorem~1.1]{AJ} obtained the uniform value when each class has capacity one and size at most $q$. This also gives equality above whenever the classes with $|P_i|>qs_i$ have total capacity less than $R$. In that case trim each such class to $qs_i$ elements, deleting exactly $D$ elements in all. At least $qR$ elements remain, since a packing uses at most $qs_i$ elements of each class. Split each remaining class into at most $s_i$ parts of size at most $q$. The $R$-sets taking at most one element per part are bases of the original matroid. Their chromatic number on the $m-D$ retained elements already reaches the upper bound.

For spanning trees and $q=2$, Alishahi and Hajiabolhassan~\cite[Theorem~1]{AHc} obtained the size of a minimum edge cut for sufficiently large dense graphs. Section~\ref{sec:special} gives this equality for all $4$-edge-connected graphs.

The first proof of the lower bound follows Sarkaria's deleted-join argument~\cite[Section~3, prime case]{Sark}. A partial assignment puts some of the ground elements into $q$ labeled bins. One treats assignments containing a basis in some bin separately from those for which no bin spans. For $q=2$ the corresponding general index bound is described by Matou\v{s}ek and Ziegler~\cite[Eq.~(2)]{MatZ}. Lange~\cite[Theorem~2 and Sections~5--6]{Lange} uses a related color complex and gives a prime-power bound from the cohomology of a hypergraph box complex. Frick~\cite[Corollary~4.7]{Fr} gives another prime-power bound under a geometric hypothesis. For our problem it would require a map of the nonspanning complex to Euclidean space under which the images of any $q$ pairwise disjoint faces have empty common intersection.

The closest labeling argument is that of Azarpendar and Jafari~\cite[pp.~4--5]{AJ}. When every bin meets a selected partition class, they use the assignment on that class to break the symmetry. In our setting one would like to label the nonspanning assignments by the closures of the bins. When all closures coincide, this label is fixed by the group. We then retain the entire assignment. The point of the level function~\eqref{eq:level} is that it allows this change of label while using the number of levels prescribed by the packing calculation in Section~\ref{sec:packing}. A second proof uses a homology theorem of Wdowinski~\cite{Wd}. Its color map is related to the Hom complex of a single edge in Iriye and Kishimoto~\cite[proof of Theorem~10 and Eq.~(3)]{IK}. We explain how their Theorem~31 and Lange's bound also give the result from the same homology estimate. The two proofs share Lemma~\ref{lem:slack} and the same topological obstruction. Section~\ref{sec:alt} compares the result with the alternation bounds on the family of bases.

We prove Theorem~\ref{thm:main} in Section~\ref{sec:packing} and Theorem~\ref{thm:diameter} in Section~\ref{sec:diameter}. Section~\ref{sec:checks} describes a formal verification of the main results. Appendix~\ref{sec:appendix} proves the homology statement we use.

\section{Coloring disjoint bases}\label{sec:packing}

Throughout this section, $N$ is a matroid on a set $E$ of $m$ elements, with rank function $\rho$ and rank $R>0$, and $q\ge2$ is an integer.

\subsection{The matroid union theorem}

Let $N^{\vee q}$ be the union of $q$ copies of $N$, that is, the matroid on $E$ whose independent sets are the unions of $q$ independent sets of $N$. By the matroid union theorem~\cite[Chapter~42]{Sch}, its rank function is
\begin{equation}\label{eq:union}
 \rho_q(A)=\min_{F\subseteq A}\bigl\{q\rho(F)+|A\setminus F|\bigr\}.
\end{equation}
A set $A\subseteq E$ contains the support of a packing if and only if $\rho_q(A)=qR$. We say that a set $F\subseteq E$ is \emph{deficient} if $\rho(F)<R$, and we define
\begin{equation}\label{eq:def}
 D=\max_{\rho(F)<R}\bigl(|F|-q\rho(F)\bigr),\qquad
 L=q(R-1)+D,\qquad b=m-L .
\end{equation}
The maximum can be restricted to flats, because the closure of a deficient set has the same rank and at least as many elements. Taking for $F$ the set of loops, we see that $D$ is at least the number of loops of $N$.

\begin{lemma}\label{lem:slack}
For every integer $q\ge2$ we have $\lambda_q(N)=\max\{0,b-q+1\}$.
\end{lemma}
\begin{proof}
Let $C$ be a subset of $E$. For a deficient set $F$ we put
\[
 s_C(F)=|(E\setminus C)\setminus F|-q(R-\rho(F)).
\]
By~\eqref{eq:union}, the set $E\setminus C$ contains the support of a packing if and only if $s_C(F)\ge0$ for all deficient sets $F\subseteq E\setminus C$. The inequality then holds for all deficient subsets $F$ of $E$, since replacing $F$ by $F\setminus C$ does not increase $s_C(F)$.

By definition, the minimum of $s_\emptyset(F)$ over all deficient sets is $m-qR-D=b-q$. Moreover, we have $s_C(F)=s_\emptyset(F)-|C\setminus F|$. If $b<q$, then there is no packing and $\lambda_q(N)=0$. Suppose that $b\ge q$. If $C$ has at most $b-q$ elements, then $s_C(F)\ge0$ for every deficient set $F$, so there is a packing whose support is disjoint from $C$. This shows that $\lambda_q(N)\ge b-q+1$. For the converse inequality, let $F$ be a deficient set with $s_\emptyset(F)=b-q$. Then $|E\setminus F|=b-q+q(R-\rho(F))\ge b$, so we can choose a set $C$ of $b-q+1$ elements outside $F$. We have $s_C(F)=-1$. Hence $E\setminus C$ does not contain the support of a packing, which means that $C$ meets all supports.
\end{proof}

If $N$ has a packing, then the supports of the packings are the bases of $N^{\vee q}$, so $\lambda_q(N)$ is the cogirth of this matroid, the minimum size of a cocircuit. We can also write the result in terms of flats. By~\eqref{eq:def} we have
\[
 b=q+\min\bigl\{|E\setminus F|-q(R-\rho(F)) : F \text{ is a flat of } N,\ F\ne E\bigr\},
\]
and Theorem~\ref{thm:main} says that $\chi(\KG^q(N))=\max\{1,\ceil{b/(q-1)}\}$ if $q$ is a prime power. For $q=2$, the upper bounds~(i) and~(ii) in~\cite[Proposition~4.6]{LMR} follow if we take for $F$ a hyperplane and the set of loops, respectively, with $m\ge2R-1$ in~(ii). For $q=2$ and loopless matroids with $m\ge2R$, both bounds were already presented by Ram\'irez Alfons\'in~\cite[slides 75 and 77]{RA}, who attributed them to Meunier, Montejano and Ram\'irez Alfons\'in.

\paragraph{A related extremum for rainbow bases.}
Lu and Meier~\cite{LM} color the ground elements. A basis is rainbow if its elements have distinct colors. Their anti-Ramsey number is the largest number of colors that can be used without producing $q$ disjoint rainbow bases. We explain how the same parameter $L$ enters their formula.

Suppose $N$ has a packing. Adjoin a disjoint rank-one summand on a set $J$ of $q$ elements, giving $\widehat N=N\oplus U_{1,q}$ of rank $R+1$. Extend the $q$ bases of a packing of $N$ by distinct elements of $J$. They form a packing of $\widehat N$, whose rank is at least two. Thus the packing case of~\cite[Theorem~3]{LM} applies. With $\widehat\rho$ the rank function of $\widehat N$, their number is
\[
 \max_{\substack{A\ \mathrm{flat\ of}\ \widehat N\\ \widehat\rho(A)\le R-1}}
 \bigl\{|A|+q(R-\widehat\rho(A))\bigr\}.
\]
Each such flat is either $F$ or $F\cup J$, with $F$ a flat of $N$. In the first case $\rho(F)\le R-1$, and every proper flat of $N$ occurs. In the second case $\rho(F)\le R-2$, and the $q$ additional elements exactly offset the increase in rank, since
\[
 |F\cup J|+q(R-\widehat\rho(F\cup J))
   = |F|+q+q(R-\rho(F)-1)=|F|+q(R-\rho(F)).
\]
The maximum over both cases is therefore $qR+D=L+q$.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:lower}

It remains to prove the lower bound. Write $q=p^a$ with $p$ prime and $a\ge1$. We take the elementary abelian group $G=(\ZZ/p)^a$ acting by translation on its $q$ elements. A finite $G$-complex here means a finite simplicial complex with a simplicial action of $G$. We consider continuous equivariant maps of the realizations. In particular, a fixed point need not be a vertex. The realizations are compact and metrizable, and their \v{C}ech and simplicial cohomology agree.

We recall the obstruction in the form we need. Suppose $X$ and $Y$ are nonempty finite $G$-complexes with no point fixed by all of $G$. If $X$ is connected and $\widetilde H^i(X;\mathbb F_p)=0$ for $i<d$, where $d\ge1$, then any $G$-map $X\to Y$ forces $\dim Y\ge d$. This is the Clapp--Puppe obstruction~\cite{CP} in the form of Volovikov~\cite[Proposition~3.1]{V00}. In the language of the fixed point free genus, the hypotheses give
\[
 d+1\le\operatorname{gen}_G(X)\le\operatorname{gen}_G(Y)\le\dim Y+1
\]
by~\cite[Section~4.4, Proposition~4.7 and Remark~4.4]{V05} and~\cite[Section~3, properties (1), (3), (4)]{KV}. Proper subgroups may fix points. We use the additive group of a vector space over $\mathbb F_p$ precisely for this estimate. The cohomological lower bound on the genus can fail for a cyclic group of the same order~\cite[Remark~4.4]{V05}.

In particular, let $G^{*m}$ be the join of $m$ copies of the discrete set $G$, with the translation action on each copy. If there is a $G$-map $G^{*m}\to Y$ with $Y$ as above, then
\begin{equation}\label{eq:genus}
                      m\le\dim Y+1.
\end{equation}
For $m=1$ this follows from nonemptiness. For $m\ge2$ the join is $(m-2)$-connected, so the assertion follows on taking $d=m-1$.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Suppose that the bases of $N$ are properly colored with $k$ colors. We will construct an equivariant map from $G^{*m}$ to a complex $Y$ of dimension $L+k(q-1)-1$ in which no point is fixed by $G$. Then~\eqref{eq:genus} gives $m\le L+k(q-1)$, that is, $b\le k(q-1)$. Since $k\ge1$, we obtain $k\ge\max\{1,\ceil{b/(q-1)}\}$, and by Lemma~\ref{lem:slack} the right-hand side is equal to $1+\ceil{\lambda_q(N)/(q-1)}$.

\emph{The domain.} A \emph{partial assignment} is a family $A=(A_\gamma)_{\gamma\in G}$ of pairwise disjoint subsets of $E$ that are not all empty. We think of $A_\gamma$ as the set of elements of $E$ that have been put into a bin with label $\gamma$. Some elements may not be in any bin. The partial assignments correspond to the nonempty faces of $G^{*m}$, whose $m$ factors are indexed by the elements of $E$. We write $A\le A'$ if $A_\gamma\subseteq A'_\gamma$ for all $\gamma\in G$. The chains of this partial order form the barycentric subdivision of $G^{*m}$, and $G$ acts on it by translating the labels of the bins.

\emph{The target.} Let $Z$ be the set of all families $(S_\gamma)_{\gamma\in G}$ of subsets of $E$ that are not constant, that is, in which the sets $S_\gamma$ are not all equal. The group $G$ acts on $Z$ by translating the index, and no element of $Z$ is fixed by $G$. Let $\partial\Delta$ be the boundary of the simplex with vertex set $G$. It has dimension $q-2$, and $G$ has no fixed point on it, because the only point of the simplex that is fixed by $G$ is its barycenter. We define $Y$ as the join of $L$ copies of the discrete set $Z$ and $k$ copies of $\partial\Delta$. If $L=0$ we omit the $Z$ factors. Then $Y$ has dimension $L+k(q-1)-1$. The action preserves each join factor. A fixed point would therefore give a fixed point in every factor with positive join coordinate, which is impossible.

\emph{The map.} We now assign a vertex of $Y$ to every partial assignment $A$. Suppose first that no bin of $A$ spans $N$. Then we define the \emph{level} of $A$ as
\begin{equation}\label{eq:level}
 \ell(A)=\sum_{\gamma\in G}\rho(A_\gamma)+\min\Bigl\{\sum_{\gamma\in G}\bigl(|A_\gamma|-\rho(A_\gamma)\bigr),\,D\Bigr\}.
\end{equation}
The number $|A_\gamma|-\rho(A_\gamma)$ is the nullity of $A_\gamma$. Since $\rho(A_\gamma)\le R-1$ for all $\gamma$, we have $\ell(A)\le L$. We also have $\ell(A)\ge1$. This is clear if some bin has positive rank. Otherwise every assigned element is a loop. At least one element is assigned, so the total nullity is at least one and $D\ge1$ by~\eqref{eq:def}. We map $A$ to a vertex in the $\ell(A)$-th copy of $Z$. If the closures $\cl(A_\gamma)$ are not all equal, we take the family $(\cl(A_\gamma))_{\gamma\in G}$. If they are all equal, we take the family $A$ itself, which is not constant because its members are disjoint and not all empty.

Suppose now that some bin of $A$ spans $N$. We fix a linear order on the set of bases of $N$, once and for all. Let $B$ be the first basis in this order that is contained in a bin of $A$, and let $\gamma$ be the label of this bin. This label is unique because the bins are disjoint and $B$ is not empty. We map $A$ to the vertex $\gamma$ in the copy of $\partial\Delta$ that belongs to the color of $B$.

This map is equivariant, because a translation of the labels changes neither $\ell(A)$ nor $B$, and it translates the family $(\cl(A_\gamma))_{\gamma\in G}$, the family $A$ and the label $\gamma$ accordingly. To see that the map is simplicial, consider a chain of partial assignments. The images of its members span a simplex of $Y$ if every copy of $Z$ contains at most one of them and if those in every copy of $\partial\Delta$ form a proper subset of $G$. We check these two conditions.

First, the chain uses at most one vertex in every copy of $Z$. Let $A\le A'$ be two members of the chain at the same level. Along the chain, the rank and the nullity of every bin can only increase, so both terms in~\eqref{eq:level} agree for $A$ and $A'$. It follows that $\rho(A_\gamma)=\rho(A'_\gamma)$, and hence $\cl(A_\gamma)=\cl(A'_\gamma)$, for all $\gamma$. If these closures are not all equal, then $A$ and $A'$ are mapped to the same vertex. Suppose that they are all equal to a flat $F$. Then $F$ is different from $E$, because no bin spans $N$. Since the sets $A_\gamma$ are disjoint subsets of $F$, each of rank $\rho(F)$, their total nullity is at most $|F|-q\rho(F)\le D$, and the same is true for $A'$. The level is then the total number of elements in the bins. Hence $A$ and $A'$ have the same number of elements in their bins, and $A\le A'$ implies $A=A'$.

Second, the vertices that the chain uses in a copy of $\partial\Delta$ form a proper subset of $G$. Otherwise, for some color, every bin of the largest assignment in the chain would contain a basis of this color. These $q$ bases would be pairwise disjoint, which is impossible since the coloring is proper.
\end{proof}

\paragraph{A second proof of the lower bound.}
We now work with assignments in which \emph{every} bin spans. We need a homology estimate for this smaller space. Wdowinski~\cite[Theorem~5.7]{Wd} states the relevant result and indicates its derivation from the proof of Theorem~5.5. For completeness, we give a proof over a field in Appendix~\ref{sec:appendix}.

Here is the criterion in Lemma~\ref{lem:span}. Let $\mathcal K$ be a simplicial complex on $V$, let $Q$ be a matroid of positive rank on $V$, and fix $j\ge1$. Suppose that for each proper flat $W$ of $Q$ the induced complex $\mathcal K[V\setminus W]$ has zero reduced homology in degree $s+j-2$, where $s$ is the rank of $Q/W$. Then the order complex of the faces spanning $Q$ has zero reduced homology in degree $j-1$. The simplices of an order complex are the chains in its poset. Throughout this proof the coefficients are in $\mathbb F_p$.

Write $\lambda=\lambda_q(N)$ and suppose the bases are properly colored with $k$ colors. If $\lambda=0$ there is nothing to prove. If $\lambda=1$, a packing exists and forces $k\ge2$, as required. Assume from now on that $\lambda\ge2$.

Take $\mathcal K=G^{*m}$ on $V=E\times G$. Its nonempty faces are the partial assignments. Let $Q$ be the direct sum of $q$ copies of $N$, one per bin, so $Q$ has rank $qR>0$. The simplices that span $Q$ then form the set $P$ of partial assignments in which every bin spans $N$. A flat $W\ne V$ of $Q$ is given by flats $F_\gamma$ of $N$, for $\gamma\in G$, that are not all equal to $E$. Let $F$ be their intersection. The vertices outside $W$ are the pairs $(e,\gamma)$ with $e\notin F_\gamma$, so they induce a join of $|E\setminus F|$ nonempty discrete sets, whose reduced homology vanishes in all degrees up to $|E\setminus F|-2$. The rank of $Q/W$ is $\sum_{\gamma\in G}(R-\rho(F_\gamma))\le q(R-\rho(F))$. The hypothesis therefore holds for $1\le j\le\lambda-1$ if
\[
 |E\setminus F|\ge q(R-\rho(F))+\lambda_q(N)-1,
\]
and this follows from~\eqref{eq:def} and Lemma~\ref{lem:slack}, because $F$ is a flat of $N$ different from $E$. Let $X$ be the order complex of $P$. It is nonempty because a packing exists. Thus $\widetilde H_i(X;\mathbb F_p)=0$ for $0\le i\le\lambda-2$. In particular $X$ is connected, and by duality over a field its reduced cohomology vanishes in the same range.

Map each assignment $A\in P$ to the family $(S_\gamma)_{\gamma\in G}$, where $S_\gamma$ is the set of colors of bases contained in $A_\gamma$. Each $S_\gamma$ is nonempty because its bin spans $N$, and the intersection of all $S_\gamma$ is empty because the coloring is proper. Order the families satisfying these conditions by coordinatewise inclusion, and let $Y$ be their order complex. The map preserves order and commutes with translation of the bins, so it induces an equivariant map $X\to Y$. Along a strict chain the sum $\sum_\gamma |S_\gamma|$ strictly increases from at least $q$ to at most $k(q-1)$. Hence $\dim Y\le k(q-1)-q$.

Neither complex has a point fixed by $G$. Such a point would have a support chain preserved by $G$, and an order-preserving permutation of a finite chain fixes every member. A fixed family would be constant. In $P$ this is impossible because the bins are disjoint and span a matroid of positive rank. In the target it contradicts nonemptiness of each set and emptiness of their intersection. Applying the obstruction above to $X\to Y$ with $d=\lambda-1$ now gives
\[
 \lambda-1\le\dim Y\le k(q-1)-q,
\]
or equivalently $\lambda\le(k-1)(q-1)$. This proves the lower bound.

\paragraph{Relation with Hom complexes.}
The second proof can also be read in terms of two complexes studied by Iriye and Kishimoto~\cite[Eq.~(3) and Theorem~31]{IK}. Let $S=\KG^q(N)$, let $T$ consist of a single $q$-edge on $q$ vertices, and retain $\lambda\ge2$. A cell of $\operatorname{Hom}(T,S)$ is a tuple of $q$ nonempty families of bases such that every choice of one basis from each family gives a packing. Order the cells by inclusion in each coordinate. Send a spanning assignment to the families of all bases in its bins. In the other direction, take the union of each family. The unions are disjoint because bases from different families must be disjoint. Both maps preserve order. Their composite on assignments can only shrink the bins, and their composite on cells can only enlarge the families. The order homotopy lemma therefore gives $X\simeq\operatorname{Hom}(T,S)$.

For clarity, the ordinary homotopy equivalence we need from~\cite[Theorem~31]{IK} is
\[
 B_0(S)\simeq \partial\Delta * \operatorname{Hom}(T,S).
\]
A nonempty face of the extended box complex $B_0(S)$ is either a full tuple as above or a partial tuple with some coordinates empty and arbitrary nonempty families in the others. Map its nonempty face poset to the ordinal sum of the nonempty proper subsets of $G$ and the cell poset above. Send a partial tuple to its support and keep a full tuple unchanged. The inverse image of the upper ideal generated by a full tuple has that tuple as a minimum. For a proper support $J$, restrict every tuple in the inverse image of its upper ideal to $J$. This decreasing order map has image with a maximum, obtained by putting all bases in every coordinate of $J$. Thus the inverse images have contractible order complexes. The poset fiber lemma applied to the opposite orders gives the equivalence, since the order complex of an ordinal sum is a join.

Joining with the $(q-2)$-sphere shifts the vanishing of reduced cohomology through degree $\lambda-2$ to vanishing through degree $\lambda+q-3$. Lange's prime-power bound~\cite[Theorem~2]{Lange} now gives $\chi(S)\ge\ceil{(\lambda+q-1)/(q-1)}$, as before.

\paragraph{Why the homological product theorem applies.}
Take $q=2$ and let $H=\KG^2(N)$ have an edge, so $\lambda\ge1$. In the notation of Daneshpajouh, Karasev and Volovikov~\cite[Definitions~2.2 and~4.2]{DKV}, the homological chromatic number of $H$ is two plus the homological index of its box complex $B(H)$. For a nonempty finite simplicial complex with a free simplicial involution, this index is the largest exponent for which the corresponding power of the first Stiefel--Whitney class of the double cover is nonzero over $\mathbb F_2$.

Use the same order complex $X$ of spanning assignments, now also for $\lambda=1$. The group $C_2$ acts freely by exchanging the bins. The two families of bases in an assignment give the two shores of a face of $B(H)$, since both are nonempty and every cross pair is adjacent. This gives an equivariant map from $X$ to the barycentric subdivision of $B(H)$.

Write $u$ for the class of the cover $X\to X/C_2$. We have $u^{\lambda-1}\ne0$. For $\lambda=1$ this follows from nonemptiness. Otherwise $X$ is connected, so transfer in degree zero is zero over $\mathbb F_2$, as each fiber has two points. In degrees $1$ through $\lambda-2$ the source of the transfer vanishes by the homology estimate. The mod-two Gysin sequence
\[
 H^i(X)\xrightarrow{\mathrm{tr}} H^i(X/C_2)
 \xrightarrow{\smile\, u} H^{i+1}(X/C_2)
\]
therefore gives injectivity of multiplication by $u$ for $0\le i\le\lambda-2$, proving the assertion. By naturality the index of $B(H)$ is at least $\lambda-1$. Adding two gives the full chromatic number $\lambda+1$. Thus~\cite[Corollaries~4.3--4.4]{DKV} gives the product equality in Section~\ref{sec:introborsuk} when both graphs have an edge. By Lemma~\ref{lem:split} the diameter graph of a matroid with at least two bases is a disjoint-base graph with an edge, possibly with extra isolated vertices. These vertices change neither the box complex nor the chromatic number.

\subsection{An asymmetric version}

In the following corollary the number of disjoint bases that we are looking for depends on the color. For uniform matroids and $t_i\ge2$ this is a result of Alon, Frankl and Lov\'asz~\cite[Corollary~1.2]{AFL}, who derive it from their theorem by adding dummy elements. A color with target one either gives the desired basis immediately or is unused. We adapt their construction.

\begin{corollary}\label{cor:mixed}
Let $N$ be a matroid of positive rank and let $t_1,\ldots,t_k$ be positive integers whose maximum $q\ge2$ is a prime power. Let $b$ be defined by~\eqref{eq:def} for this value of $q$. If $b>\sum_{i=1}^k(t_i-1)$, then for every coloring of the bases of $N$ with colors $1,\ldots,k$ there is a color $i$ such that $t_i$ pairwise disjoint bases have color $i$. If $b\le\sum_{i=1}^k(t_i-1)$, then there is a coloring for which no such color $i$ exists.
\end{corollary}
\begin{proof}
Suppose first that $b>\sum_i(t_i-1)$, and let a coloring of the bases of $N$ be given. For every color $i$ we take a set $J_i$ of $q-t_i$ new elements, and we let $J$ be the union of these disjoint sets. Let $N'$ be the matroid obtained from $N$ by adding the elements of $J$ as coloops and then truncating to rank $R$. The bases of $N'$ that contain no new element are the bases of $N$. If $F\subseteq E$ and $I\subseteq J$, and if $F\cup I$ is deficient in $N'$, then $F\cup I$ has rank $\rho(F)+|I|$ and
\[
 |F\cup I|-q\bigl(\rho(F)+|I|\bigr)=|F|-q\rho(F)-(q-1)|I|.
\]
Hence the number $D$ is the same for $N$ and $N'$. Since $N$ and $N'$ have the same rank, the value of $b$ for $N'$ is
\[
 b+\sum_{i=1}^k(q-t_i)>\sum_{i=1}^k(t_i-1)+\sum_{i=1}^k(q-t_i)=k(q-1).
\]
We extend the coloring to $N'$ by giving every basis that contains a new element the color $i$ of the first set $J_i$ that it meets. By Theorem~\ref{thm:main} and Lemma~\ref{lem:slack}, a proper coloring of the bases of $N'$ needs more than $k$ colors. Hence there are $q$ pairwise disjoint bases of $N'$ with the same color $i$. At most $q-t_i$ of them meet $J_i$, and the others contain no new element. We have found $t_i$ pairwise disjoint bases of $N$ with color $i$.

Conversely, suppose that $b\le\sum_i(t_i-1)$. We may assume that $t_k=q$. By Lemma~\ref{lem:slack} we have $\lambda_q(N)\le\sum_{i<k}(t_i-1)$. Hence there are disjoint sets $C_1,\ldots,C_{k-1}$ with $|C_i|\le t_i-1$ whose union meets the support of every packing. We give a basis the smallest color $i$ for which it meets $C_i$, and we give it the color $k$ if there is no such $i$. For $i<k$, at most $t_i-1$ pairwise disjoint bases have color $i$. There are no $q$ pairwise disjoint bases of color $k$, since they would form a packing whose support does not meet the sets $C_i$.
\end{proof}

\subsection{Spanning trees and matroids of rank two}\label{sec:special}

\paragraph{Spanning trees.}
Let $N$ be the cycle matroid of a connected graph with at least two vertices, so that its bases are the spanning trees. Each proper flat $F$ consists of the internal edges of a partition of the vertices into $j\ge2$ parts inducing connected subgraphs. Conversely, every such partition gives a flat. Its rank is $R-j+1$, and $E\setminus F$ is the set of edges joining different parts. Thus $b$ is the minimum of $|E\setminus F|-q(j-2)$ over these partitions. We obtain the same minimum over all partitions with at least two parts. Splitting a disconnected part into its connected components leaves the crossing edges unchanged and decreases the expression. Equivalently, $b\ge q+\ell$ means that every nontrivial partition has at least $q(j-1)+\ell$ crossing edges. This is $(q,\ell)$-partition-connectivity. The corresponding problem of meeting every union of $q$ edge-disjoint spanning trees is treated by B\'erczi, Bern\'ath, Kir\'aly and Pap~\cite[Section~2 of the report]{BBKP}. For $\ell\ge q$ they recall, citing Frank, that this condition is equivalent to $(q+\ell)$-edge-connectivity. Hence the evaluation of $b$ below is known. We include the count to make its application to coloring explicit.

Suppose the edge connectivity is $\kappa\ge2q$. At least $\kappa$ edges leave each part, so $|E\setminus F|\ge j\kappa/2$ and
\[
 |E\setminus F|-q(j-2)\ge\kappa+(j-2)\Bigl(\frac{\kappa}{2}-q\Bigr)\ge\kappa .
\]
Both sides of a minimum cut induce connected subgraphs, since otherwise the edges leaving one component would give a smaller cut. This two-part partition gives equality, so $b=\kappa$. For prime powers $q$, Theorem~\ref{thm:main} gives
\[
 \chi(\KG^q(N))=\ceil{\frac{\kappa}{q-1}} .
\]
The hypothesis $\kappa\ge2q$ cannot be weakened to $\kappa\ge2q-1$. For $K_{2q}$ we have $\kappa=2q-1$, and the same count gives $|E\setminus F|-q(j-2)\ge2q-j/2\ge q$, with equality for the partition into singletons. Thus $b=q$, so a packing exists by Lemma~\ref{lem:slack}. Every packing uses all $q(2q-1)$ edges. Color each spanning tree according to whether it contains a fixed edge. Exactly one tree per packing contains it, so the chromatic number is two for every $q\ge2$, whereas $\ceil{\kappa/(q-1)}=3$. The case $K_4$ already appears in Alishahi and Hajiabolhassan~\cite[p.~4]{AHc}.

In particular, for $q=2$ the chromatic number is $\kappa$ for every $4$-edge-connected graph. Alishahi and Hajiabolhassan~\cite[Theorem~1, with their parameter $r=0$]{AHc} proved this equality for sufficiently large simple graphs of minimum degree at least $\alpha$ times their order, for any fixed $5/6<\alpha<1$. L\'opez Campos~\cite[Proposition~17, p.~91]{LC} gave the lower bound $u$ for $2u$-edge-connected graphs.

\paragraph{Rank two.}
Now let $N$ have rank two, and let $q\ge2$ be arbitrary. The elements of $N$ that are not loops are the vertices of a complete multipartite graph whose classes are the parallel classes of $N$. The bases of $N$ are the edges of this graph, and a set of pairwise disjoint bases is a matching. For $q=2$ this interpretation appears in~\cite[Section~3.4.2]{LC}. If this graph has $m_0$ vertices and its largest class has $m_1$ elements, then $b=\min\{m_0-q,m_0-m_1\}$. The condition $b>\sum_i(t_i-1)$ in Corollary~\ref{cor:mixed} with $q=\max_i t_i$ therefore says that the graph has more than $q+\sum_i(t_i-1)$ vertices and that its minimum degree is greater than $\sum_i(t_i-1)$. Omidi, Raeisi and Rahimi~\cite[Corollary~1.4]{ORR} proved that every graph with these two properties has, in any coloring of its edges with $k$ colors, a matching of $t_i$ edges of some color $i$. For matroids of rank two this gives the first part of the corollary without the assumption that $q$ is a prime power.

\subsection{How far can alternation bounds fall short?}\label{sec:alt}

One might try to obtain Theorem~\ref{thm:main} by choosing a suitable order of the ground set in the alternation bound of Alishahi and Hajiabolhassan. We show that even the best order can give an arbitrarily large additive error at rank three.

Fix a linear order of $E$. Select a subsequence and label its terms from $\{1,\ldots,q\}$ so that consecutive labels differ and each label class is nonspanning in $N$. Take the maximum possible length, then minimize over orders to obtain $\operatorname{alt}_q$. For $q=2$, requiring only that at least one class be nonspanning gives $\operatorname{salt}$. These are the alternation parameters of the hypergraph on $E$ whose edges are the bases. In the signed-vector definitions one can discard all entries outside the chosen subsequence, since subsets of nonspanning sets are nonspanning. The lower bounds are
\[
 \chi(\KG^q(N))\ge\ceil{\frac{m-\operatorname{alt}_q}{q-1}},
 \qquad \chi(\KG^2(N))\ge m+1-\operatorname{salt}
\]
by~\cite[Theorem~1 of the preprint]{AH} and~\cite[Theorem~A]{AHs}. We use only this representation by bases. The graph invariants in~\cite{AHs} take a further maximum over representations by homomorphically equivalent Kneser graphs. Our comparison does not address that maximum.

Abyazi Sani and Alishahi~\cite[Example~1, Lemma~10, Observation~11 and Proposition~12]{ASA} already give an unbounded gap for the first bound as the rank grows. Their family consists of the $k$-subsets of an $n$-set that are not contained in a specified $a$-set. These are the bases of a rank-$k$ truncation of a partition matroid with capacity $k-1$ on that class and no other restriction. For example, take $q=4$, $k=3t+1$, $a=4k-1$ and $n=a+3(k-1)$ with $t\ge1$ integral. Their chromatic number is $\ceil{(n-a)/3}=3t$, while the first bound is at most $\ceil{(n-a-2(k-1))/3}=t$. We keep the rank fixed and determine the largest gap for prescribed maximum size of a nonspanning set.

\paragraph{An eight-element example.}
Adjoin a point to the Fano plane without putting it on any of the seven lines. In the resulting rank-three matroid the bases are all triples except those seven lines. We have $D=0$ for $q=2$, so Theorem~\ref{thm:main} gives four colors. Close an arbitrary order into a cycle. Only six consecutive pairs avoid the new point, and each lies on just one Fano line. Some line therefore has no consecutive pair. Select its three points and one intervening point in each of the two internal gaps in the linear order. The two classes of this alternating sequence of length five are nonspanning, one a line and the other a pair. Prepending or appending a point from the remaining gap gives length six with one class still nonspanning. Thus both bounds give at most three.

In fact both bounds equal three. An alternating sequence of length six with both classes nonspanning would require two disjoint Fano lines. For the other bound, label the Fano points by the nonzero three-bit vectors, written as integers $1,\ldots,7$, and the extra point by $8$. A triple is a line precisely when its three vectors sum to zero over $\mathbb F_2$. In the order $1,2,3,4,5,7,8,6$, a sequence of length seven would need its three-element class to be a line, since a four-element class spans. The three positions must be internal and pairwise nonconsecutive. Avoiding point $8$ leaves only positions $2,4,6$, and the points $2,4,7$ do not sum to zero. Hence $\operatorname{alt}_2=5$ and $\operatorname{salt}=6$.

\begin{proposition}\label{prop:alt}
Fix a prime power $q\ge2$, a rank $R\ge3$ and an integer $w\ge R-1$. Among matroids of rank $R$ on $m$ elements whose largest nonspanning set has size $w$, the largest difference between the chromatic number and the first bound above is
\[
 \ceil{\frac{m-\max\{w,q(R-1)\}}{q-1}}-\ceil{\frac{m-qw}{q-1}}
\]
for every sufficiently large $m$. For $q=2$ the maximum for the second bound is the same, and both maxima are attained simultaneously. In particular the maximum difference is $w$ when $w\ge q(R-1)$.
\end{proposition}

\begin{proof}
Assume $m\ge qw+1$. We have $\operatorname{alt}_q\le qw$ and, for $q=2$, $\operatorname{salt}\le2w+1$, since the class sizes in a two-label alternating sequence differ by at most one. Also $L=q(R-1)+D\ge\max\{w,q(R-1)\}$ by using the empty set and a largest nonspanning set in~\eqref{eq:def}. Theorem~\ref{thm:main} and Lemma~\ref{lem:slack} now give the claimed upper bound on the difference.

We need a family of $w$-element blocks, any two meeting in at most one point, with the following property. In every linear order there is a subsequence of length $qw+1$ whose first $qw$ points run through $q$ disjoint blocks in turn, one point from each block in each of $w$ rounds. The final point is outside those blocks. This follows directly from the ordering property of Bhat, Ne\v{s}et\v{r}il, Reiher and R\"odl~\cite[Lemma~3.1 and Remark~3.2]{BNRR}. Take their Steiner $(w,2)$-system to consist of $q$ disjoint edges and one isolated point, with the prescribed interleaving and the isolated point last. Their lemma supplies a finite Steiner $(w,2)$-system containing this pattern in every order. We may add unused points to reach any sufficiently large size $m$.

There is another construction via Property~O of Duffus, Kay and R\"odl~\cite{DKR}. By Jiang, Lamaison and Ouyang~\cite[Definition~1.4 and Theorem~1.5]{JLO}, for every sufficiently large length there is a finite family of ordered tuples of distinct points of that length, any two sharing at most one point, such that every linear order respects some tuple. Take length at least $qw+1$ and keep just the first $qw+1$ entries of each tuple. Both properties persist. Group the first $qw$ entries by position modulo $q$ to obtain the blocks.

Declare all sets of size at most $R-1$ independent, and declare an $R$-set independent precisely when it lies in no block. No larger set is independent. To check augmentation, only an $(R-1)$-set $I$ and an independent $R$-set $B$ need consideration. Since $|I|\ge2$, at most one block contains $I$. If there is one, choose an element of $B$ outside that block, and otherwise choose any element of $B\setminus I$. This gives the required extension. Independent $R$-sets exist since one can extend a given $I$ in the same way using $E$ in place of $B$.

Every nonspanning set of size at least $R$ lies in one block. Fix $R-1$ of its elements and apply the preceding uniqueness to each remaining element. Each block has rank $R-1$, so the largest nonspanning size is $w$. Since smaller ranks occur only on independent sets, $D=\max\{0,w-q(R-1)\}$.

Finally, for any linear order take a subsequence with the prescribed block pattern. The block labels along its first $qw$ entries alternate, giving $\operatorname{alt}_q=qw$. When $q=2$, continuing the alternation through the last entry leaves one class unchanged, giving $\operatorname{salt}=2w+1$.
\end{proof}

The same examples also give the maximum gap for the ordinary and equitable colorability-defect bounds~\cite[Section~1]{ASA}. At most $qw$ elements can be covered by $q$ nonspanning classes in any of the matroids under consideration. In the examples, the $q$ disjoint blocks cover $qw$ elements with equal class sizes. Both defects are therefore $m-qw$, giving the same lower bound as ordinary alternation here.

\section{The Borsuk number}\label{sec:diameter}

In this section $M$ is a matroid with at least two bases, and its ground set $E$ has $n$ elements. Let $r$ be its rank function and let $R$ be its rank. We denote by $\Gamma(M)$ the graph whose vertices are the bases of $M$ and in which two bases are adjacent if their distance is the diameter of the set of all bases. A set of bases has smaller diameter than the set of all bases if and only if no two of its members are adjacent in $\Gamma(M)$. Hence
\begin{equation}\label{eq:gamma}
 f(M)=\chi(\Gamma(M)).
\end{equation}

\subsection{Reduction to disjoint bases}

For every subset $F$ of $E$ we put $g(F)=|F|-2r(F)$. This extends the score that we defined for cyclic flats. Let $H$ be a subset of $E$ for which $g(H)$ is as large as possible, and let
\[
             C=E\setminus H,\qquad M_H=(M|H)\oplus(M^*|C),
\]
where $M^*$ is the dual of $M$. The following lemma reduces the study of $\Gamma(M)$ to disjoint bases of $M_H$. It belongs to the theory of maximally distant bases, which goes back to the work of Kishi and Kajitani~\cite{KiKa} on maximally distant trees in graphs. Bruno and Weinberg~\cite{BW} studied maximally distant bases in matroids. For tightness of most distant bases in the matroid union formula, see Narayanan~\cite[Theorem~1.7.2, proof of~(v)]{Nar}.

\begin{lemma}\label{lem:split}
The matroid $M_H$ has positive rank and two disjoint bases. For a basis $U$ of $M$ let
\[
             \varphi(U)=(U\cap H)\cup(C\setminus U).
\]
Then $\varphi$ is a bijection from the set of bases $U$ of $M$ with $|U\cap H|=r(H)$ to the set of bases of $M_H$. Two such bases $U$ and $V$ are adjacent in $\Gamma(M)$ if and only if $\varphi(U)$ and $\varphi(V)$ are disjoint. All other bases of $M$ are isolated vertices of $\Gamma(M)$.
\end{lemma}
\begin{proof}
Let $U$ be a basis of $M$. The set $U\cap H$ is independent in $M|H$. The set $C\setminus U$ is contained in the basis $E\setminus U$ of $M^*$, so it is independent in $M^*|C$. Hence $\varphi(U)$ is independent in $M_H$. The rank of $C$ in $M^*$ is $|C|-R+r(H)$, so $M_H$ has rank $R_H=2r(H)+|C|-R$. Counting elements, we get
\begin{equation}\label{eq:size}
 |\varphi(U)|=|U\cap H|+|C|-(R-|U\cap H|)=R_H-2\bigl(r(H)-|U\cap H|\bigr).
\end{equation}
Therefore $\varphi(U)$ is a basis of $M_H$ if and only if $|U\cap H|=r(H)$. The map $\varphi$ is injective, since $U$ can be recovered from $\varphi(U)$. To see that all bases of $M_H$ are obtained, let $I$ be a basis of $M|H$ and let $J$ be a basis of $M^*|C$. Since $M^*|C$ is the dual of the contraction $M/H$, the set $C\setminus J$ is a basis of $M/H$. Hence $U=I\cup(C\setminus J)$ is a basis of $M$, and $\varphi(U)=I\cup J$.

Let $U$ and $V$ be any two bases of $M$. Passing from $U$ to $\varphi(U)$ replaces $U\cap C$ by its complement in $C$, so we have $|U\symd V|=|\varphi(U)\symd \varphi(V)|$. By~\eqref{eq:size} this number is at most $2R_H$, and it is equal to $2R_H$ if and only if $\varphi(U)$ and $\varphi(V)$ are disjoint bases of $M_H$. It remains to show that the distance $2R_H$ occurs. We apply~\eqref{eq:union} to two copies of $M$. Since every independent set is contained in a basis, the largest size of the union of two bases is
\[
 \min_{F\subseteq E}\bigl\{2r(F)+|E\setminus F|\bigr\}=n-\max_{F\subseteq E}g(F)=n-g(H)=2r(H)+|C|.
\]
If $U$ and $V$ are bases for which this size is attained, then $|U\symd V|=2|U\cup V|-2R=2R_H$. Thus $2R_H$ is the diameter of the set of all bases. It is positive because $M$ has at least two bases.
\end{proof}

\subsection{Proof of the inequality}\label{sec:bound}

We first show that $f(M)\le n$. If $|U\cap H|=r(H)$, then by Lemma~\ref{lem:split} the set $\varphi(U)$ is a basis of $M_H$, and it is not empty because $M_H$ has positive rank. We color $U$ by one of the elements of $\varphi(U)$. By the same lemma, adjacent bases have different colors. The other bases are isolated in $\Gamma(M)$ and may have any color. This coloring uses at most $n$ colors, and $f(M)\le n$ follows from~\eqref{eq:gamma}.

Now let $M_1,\ldots,M_c$ be the connected components of $M$. Since $M$ has at least two bases, one of the components has at least two bases, say $M_1$. All components are nonempty, so $M_1$ has at most $n-c+1$ elements. By~\cite[Proposition~4.2]{LMR} we have $f(M)\le f(M_1)$, and by the first part of the proof $f(M_1)$ is at most the number of elements of $M_1$. Hence $f(M)\le n-c+1$, which is the inequality in Theorem~\ref{thm:diameter}.

\paragraph{A refinement of the $n$-color bound.}
Discard the isolated vertices of $\Gamma(M)$. By Lemma~\ref{lem:split}, each remaining basis gives a reflected incidence vector with exactly $R_H$ ones. These vectors lie in the $R_H$-shell about the origin and have Hamming diameter $2R_H$. McCammond and Ziegler~\cite[Corollary~5.3]{MZ} therefore give $f(M)\le n-2R_H+2$.

\subsection{Proof of the formula}\label{sec:formula}

We now show that $f(M)=2+g_1-g_2$. The proof has four steps.

\emph{Step 1. Sets with the largest score.} We claim that $H$ is a cyclic flat. If $H$ were not a flat, we could add an element of its closure and increase $g$ by one. If $M|H$ had a coloop, we could remove it and again increase $g$ by one. Both are impossible by the choice of $H$. In particular, $g_1=g(H)$. The same argument shows that $g$ attains its maximum over all sets of rank less than $R$ on a cyclic flat, since the two operations do not increase the rank.

The smallest cyclic flat of $M$ is the set of loops, and the largest one is the complement of the set of coloops. If the two coincide, then every element is a loop or a coloop and $M$ has only one basis. Since $M$ has at least two bases, it has at least two cyclic flats.

\emph{Step 2. Matroids with two disjoint bases.} Let $T$ be a matroid that either has two disjoint bases or has rank zero. Let $E_T$ be its ground set, $r_T$ its rank function and $g_T$ its score function. The rank-zero case will allow us to handle a trivial summand. By~\eqref{eq:union} we have $2r_T(E_T)\le 2r_T(F)+|E_T\setminus F|$ for all $F\subseteq E_T$, and this is trivial if $T$ has rank zero. In other words, $g_T(F)\le g_T(E_T)$, so $E_T$ has the largest score among all subsets of $E_T$. In particular, it is a cyclic flat by Step~1. We define the \emph{gap} of $T$ as
\[
 d(T)=g_T(E_T)-\max\bigl\{g_T(F): F \text{ is a cyclic flat of } T,\ F\ne E_T\bigr\}.
\]
If $T$ has rank zero, then $E_T$ is its only cyclic flat, and we put $d(T)=\infty$.

Suppose that $T$ has positive rank. We claim that $\chi(\KG^2(T))=2+d(T)$. By Lemma~\ref{lem:slack} and Theorem~\ref{thm:main} with $q=2$, the chromatic number is $\max\{1,b\}$, and $b\ge2$ because $T$ has a packing. Hence it is equal to $b=|E_T|-2(r_T(E_T)-1)-D=2+g_T(E_T)-D$, where $D$ is the largest score of a deficient set of $T$. By Step~1 it is attained by a cyclic flat, and a flat of $T$ is deficient if and only if it is different from $E_T$. This proves the claim.

Now let $T_1$ and $T_2$ be two such matroids, allowing either summand to have rank zero. When both ranks are zero, the three gaps below are infinite. Otherwise at least one summand has a proper cyclic flat. The cyclic flats of $T_1\oplus T_2$ are the unions $F_1\cup F_2$ of a cyclic flat of $T_1$ and a cyclic flat of $T_2$, and the score of $F_1\cup F_2$ is the sum of the scores of $F_1$ and $F_2$. Since $E_{T_1}$ and $E_{T_2}$ have the largest scores, the largest score of a cyclic flat $F_1\cup F_2$ other than the whole ground set is attained with $F_1=E_{T_1}$ or $F_2=E_{T_2}$. Therefore
\begin{equation}\label{eq:gapsum}
 d(T_1\oplus T_2)=\min\{d(T_1),d(T_2)\}.
\end{equation}

\emph{Step 3. Cyclic flats comparable with $H$.} By Lemma~\ref{lem:split}, the matroid $M_H$ has two disjoint bases. Hence each of its two summands has two disjoint bases or rank zero, and Step~2 applies to both. Together with~\eqref{eq:gamma} we obtain
\begin{equation}\label{eq:twogaps}
 f(M)=\chi(\KG^2(M_H))=2+\min\{d(M|H),d(M^*|C)\}.
\end{equation}
We express the two gaps in terms of $M$. Since $H$ is a flat, the cyclic flats of $M|H$ are the cyclic flats $F$ of $M$ with $F\subseteq H$. Hence $d(M|H)$ is the difference between $g(H)$ and the largest score of a cyclic flat that is properly contained in $H$, or $\infty$ if there is no such flat. For the second gap we recall that $F$ is a cyclic flat of $M$ if and only if $E\setminus F$ is a cyclic flat of $M^*$. The formula for the rank function of the dual gives
\[
               g_{M^*}(E\setminus F)=g(F)+2R-n .
\]
In particular, $C$ is a cyclic flat of $M^*$, and the cyclic flats of $M^*|C$ are the complements of the cyclic flats $F$ of $M$ with $F\supseteq H$. Hence $d(M^*|C)$ is the difference between $g(H)$ and the largest score of a cyclic flat that properly contains $H$, or $\infty$ if there is no such flat. By~\eqref{eq:twogaps} we have $f(M)=2+g(H)-g'$, where $g'$ is the largest score of a cyclic flat that is different from $H$ and comparable with $H$.

\emph{Step 4. The other cyclic flats.} It remains to show that $g'=g_2$. Let $F$ be a cyclic flat that is not comparable with $H$. The function $g$ is supermodular because the rank function is submodular. Since $g(H\cap F)\le g(H)$, we obtain
\[
 g(H\cup F)\ge g(F)+g(H)-g(H\cap F)\ge g(F).
\]
Let $F'$ be the closure of $H\cup F$. It has the same rank as $H\cup F$, so $g(F')\ge g(H\cup F)\ge g(F)$. The flat $F'$ is cyclic, because $H\cup F$ is a union of circuits and every element added by the closure lies on a circuit contained in $F'$. It properly contains $H$, since $F$ is not contained in $H$. Thus $g(F)\le g(F')\le g'$. We conclude that $g'$ is the largest score of a cyclic flat different from $H$. This number is $g_2$, and the formula is proved.

\subsection{Direct sums}

Let $M$ and $M'$ be arbitrary matroids. If a matroid has only one basis, then every element is a loop or a coloop, and the set of loops is its only cyclic flat. Conversely, by Step~1 a matroid with only one cyclic flat has only one basis. If both matroids have only one basis, then so does $M\oplus M'$, and both sides of the equality in Theorem~\ref{thm:diameter} are infinite. Otherwise we can apply the formula to $M\oplus M'$. Its cyclic flats are the unions of a cyclic flat of $M$ and a cyclic flat of $M'$, and their scores are the sums of the two scores. The largest score is obtained from two cyclic flats with the largest scores. For any different pair the loss in score is the sum of two nonnegative losses. The least loss is therefore attained by changing just one flat, to one of second largest score in its summand. This also covers ties, for which the loss is zero. The difference between the two largest scores of $M\oplus M'$ is therefore the smaller of the corresponding differences for $M$ and $M'$. If one of the two matroids has only one cyclic flat, then it is the difference for the other one. This proves $f(M\oplus M')=\min\{f(M),f(M')\}$ and completes the proof of Theorem~\ref{thm:diameter}.

\begin{example}
Let $M$ be the matroid of rank three on seven elements $x_1,x_2,x_3,y_1,y_2,y_3,y_4$ whose bases are the three-element sets that contain at most one of the elements $y_j$. Thus $y_1,\ldots,y_4$ are parallel. Neither $M$ nor $M^*$ has two disjoint bases, so this is a case in which the reduction of Lemma~\ref{lem:split} is needed. The cyclic flats of $M$ are the empty set, the parallel class $H=\{y_1,\ldots,y_4\}$ and the whole ground set. Their scores are $0$, $2$ and $1$, so Theorem~\ref{thm:diameter} gives $f(M)=2+2-1=3$, while the general bound is $n-c+1=7$ because $M$ is connected. The equality $f(M)=3$ can also be seen directly. The basis $\{x_1,x_2,x_3\}$ is an isolated vertex of $\Gamma(M)$. Each of the other twelve bases is determined by the element $y_j$ that it contains and the element $x_i$ that it does not contain, and two of them are adjacent if and only if they differ in both respects. We obtain a proper coloring with three colors if we use the index $i$ as the color, and three colors are needed because there is a triangle.
\end{example}

\begin{remark}\label{rem:intersect}
Let $\delta$ be the smallest size of an intersection of two bases of $M$, and let $K$ be the set of its $h$ coloops. Every basis contains $K$. We claim that if $\delta>h$, then
\[
 f(M)\le\delta-h+2\le R-h+1 .
\]
By the union calculation in the proof of Lemma~\ref{lem:split} the largest union of two bases has size $n-g_1$, so $\delta=2R-n+g_1=g_1-g(E)$. The largest cyclic flat $E\setminus K$ has rank $R-h$ and score $g(E)+h$. Since this score is strictly less than $g_1$, it is at most $g_2$. The claim follows from Theorem~\ref{thm:diameter} and the inequality $\delta\le R-1$ for matroids with at least two bases.

In particular, if $M$ has no coloops and every two bases intersect, then $f(M)\le\delta+2\le R+1$. Equality holds throughout for $U_{R,R+1}$ with $R\ge2$, since any two distinct bases have distance two. On this domain the estimate improves the bound $2^{R-2}(R+2)^2$ in~\cite[Theorem~1.3]{LMR}.

As stated in~\cite[Theorem~1.3]{LMR}, the bound assumes only that every two bases intersect and there are at least two bases. It can fail when $\delta=h$. For example, all $m$ bases of $U_{1,1}\oplus U_{1,m}$ contain the coloop, and each pair of distinct bases has distance two. Thus $m=17$ requires seventeen parts while the rank-two bound gives sixteen. In fact, $U_{R-1,R-1}\oplus U_{1,m}$ gives unbounded $f$ at each fixed rank $R\ge2$ as $m$ grows. The reduction to a connected matroid in~\cite[Section~5.3]{LMR} can lose the intersection property when all forced intersection comes from coloops.
\end{remark}

\section{Formal verification}\label{sec:checks}

The statements of Theorems~\ref{thm:main} and~\ref{thm:diameter}, Lemma~\ref{lem:slack} and Corollary~\ref{cor:mixed}, and the formula for $\chi(\KG^2(M\oplus M'))$ in Section~\ref{sec:introborsuk}, have been verified with the proof assistant Lean (version 4.37.0-rc2). The formalization uses the library Mathlib and the results on matroid union in \href{https://github.com/cslib-community/cslib-frontier}{CslibFrontier}. The \href{https://github.com/ryancgoodfellow-byte/matroid-borsuk-lean/tree/726cf8797b55e87319fa868e8cf8a185ad4942f4}{Lean sources and checking instructions} (revision \texttt{726cf8797b55}) include a declaration audit. Its axiom reports list only propositional extensionality, the axiom of choice and quotient soundness.

Lean proves the coloring lower bound by a finite cochain argument. It verifies the conclusion of Theorem~\ref{thm:main} independently of both topological arguments in Section~\ref{sec:lower}. Both printed proofs, the discussion of Hom complexes and graph products in that section, and the argument in Appendix~\ref{sec:appendix} lie outside the formalization. The checks also exclude Sections~\ref{sec:special} and~\ref{sec:alt}, Example~3.2 and Remark~\ref{rem:intersect}, and the historical attributions.

The table gives the main declarations in the namespace \texttt{MatroidPaper}. For Corollary~\ref{cor:mixed} the formal statement takes a maximizing value $D$ as input. Its existence follows from finiteness and is also part of the deletion lemma. The corollary, the equality for disjoint-base graphs and the geometric statement use finite ambient types. We may take the finite ground sets themselves as the types. The geometric statement concerns partitions of the whole polytope. It measures diameter by the supremum of squared distances, which preserves strict comparisons.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
Statement & Declaration\\[2pt]
\hline\rule{0pt}{12pt}%
Theorem~\ref{thm:main} & \texttt{LMR.all\us{}ground\us{}coloring}\\
$f(M)=2+g_1-g_2$ & \texttt{LMR.literal\us{}scores\us{}finite}\\
$f(M)\le n-c+1$ & \texttt{LMR.conjecture}\\
$f(M\oplus M')=\min\{f(M),f(M')\}$ & \texttt{LMR.sum\us{}f}\\
Graph equality in Section~\ref{sec:introborsuk} (positive ranks) & \texttt{Thesis.question\us{}4}\\
The base polytope has Borsuk number $f(M)$ & \texttt{LMR.split\us{}iff}\\
Lemma~\ref{lem:slack} & \texttt{Deletion.deletion\us{}formula}\\
Corollary~\ref{cor:mixed} & \texttt{Converse.mixed\us{}target\us{}iff}
\end{tabular}
\end{center}

\appendix
\section{The homology of spanning faces}\label{sec:appendix}

Here we prove the part of Wdowinski's Theorem~5.7 used in Section~\ref{sec:lower}. We use the two copies of the ground set from the proof of~\cite[Theorem~5.5]{Wd} and give a relative chain argument over a field. All complexes are finite and contain the empty face.

\begin{lemma}[Wdowinski]\label{lem:span}
Let $\mathcal K$ be a simplicial complex on $V$ and let $Q$ be a matroid of positive rank on $V$. Let $X$ be the order complex of the faces of $\mathcal K$ spanning $Q$, ordered by inclusion. Fix a field and an integer $j\ge1$. For every proper flat $W$ of $Q$, suppose that
\[
 \widetilde H_{s+j-2}\bigl(\mathcal K[V\setminus W]\bigr)=0,
 \qquad s=\operatorname{rank}(Q/W),
\]
where brackets denote an induced subcomplex. Then $\widetilde H_{j-1}(X)=0$ over the same field.
\end{lemma}

\begin{proof}
Write $V=\{1,\ldots,v\}$ and let $\mathcal I$ be the independence complex of $Q^*$. For $S\subseteq V$, form the join
\[
 J_S=\mathcal K[S]*\mathcal I[S],
\]
using superscripts $1$ and $0$ to distinguish the copies of $S$ in the first and second factors, respectively. We take augmented simplicial chains, so $\{\varnothing\}$ has one-dimensional reduced homology in degree $-1$.

\emph{Homology of the joins.} We claim that
\begin{equation}\label{eq:joinvanish}
  \widetilde H_{|S|+j-2}(J_S)=0 \qquad(S\ne\varnothing).
\end{equation}
Put $W=V\setminus S$. If $W$ is not flat, an element of its closure outside $W$ is a loop of $Q/W$, hence a coloop of $(Q/W)^*=Q^*|S$. In this case $J_S$ is a cone.

Otherwise $Q^*|S$ has rank $|S|-s$. The independence complex of a rank-$u$ matroid has reduced homology concentrated in degree $u-1$. To see this, discard loops and induct on the ground set size. Rank zero gives $\{\varnothing\}$, and a coloop gives a cone. In the remaining case choose a nonloop $e$. The complex is the union of the deletion complex and the cone with apex $e$ on the contraction complex. Their intersection is the contraction complex. Deletion and contraction have ranks $u$ and $u-1$, respectively, so reduced Mayer--Vietoris gives the assertion.

The augmented chains of a join are the tensor product of the augmented chain complexes with degrees shifted up by one. Over a field the only possible contribution to~\eqref{eq:joinvanish} is therefore
\[
 \widetilde H_{s+j-2}(\mathcal K[S])\otimes
 \widetilde H_{|S|-s-1}(\mathcal I[S]).
\]
The first factor vanishes by hypothesis.

\emph{Requiring every index.} For $T\subseteq S$ let $C(S,T)$ be the augmented chains of $J_S$ modulo the subcomplex generated by faces missing both copies of at least one index in $T$. For $T=\varnothing$ we quotient by zero. If $i\in T$, there is a short exact sequence
\[
 0\longrightarrow C(S\setminus\{i\},T\setminus\{i\})
 \longrightarrow C(S,T\setminus\{i\})
 \longrightarrow C(S,T)\longrightarrow0 .
\]
The kernel of the quotient is spanned by the surviving faces missing index $i$.

We show by induction on $|T|$ that $H_{|S|+j-2}(C(S,T))$ vanishes except possibly when $S=T$ and $j=1$, in which case its dimension is at most one. For $T=\varnothing$ use~\eqref{eq:joinvanish} and $J_\varnothing=\{\varnothing\}$. Otherwise the middle complex has zero homology in the indicated degree by induction, since $T\setminus\{i\}\ne S$. The connecting map therefore injects the group in question into the corresponding group for $(S\setminus\{i\},T\setminus\{i\})$ one degree lower. This proves the claim.

\emph{Recovering the order complex.} The surviving faces for $C(V,V)$ have the form
\[
 B^1\cup(V\setminus A)^0,\qquad A\subseteq B,\quad B\in\mathcal K,\quad A\text{ spans }Q .
\]
Every index occurs if and only if $A\subseteq B$. The complement of $A$ is independent in $Q^*$ precisely when $A$ contains a basis of $Q$. Associate to this face the coordinate cube $[\mathbf{1}_A,\mathbf{1}_B]$ in $[0,1]^v$. Every set between $A$ and $B$ is a spanning face, so these cubes form a cubical subcomplex. Triangulating each cube by chains of its vertices under inclusion gives exactly $X$, since every chain lies in the cube determined by its least and greatest members.

A cube of dimension $d=|B\setminus A|$ corresponds to a simplex of dimension $v+d-1$. Orient its free coordinates in increasing order and order the simplex vertices by index, with $i^0$ preceding $i^1$. Send the oriented cube to its oriented simplex multiplied by
\[
 (-1)^{\sum_{i\in B\setminus A}(i-1)} .
\]
This identifies the ordinary cubical boundary with the quotient boundary. Deleting a singleton index gives zero in the quotient. If $i$ is the $a$-th free coordinate, there are $(i-1)+(a-1)$ vertices before $i^0$. Removing $i^0$ or $i^1$ gives the upper or lower face, respectively. The two simplicial signs are the cubical signs $(-1)^{a-1}$ and $-(-1)^{a-1}$ times $(-1)^{i-1}$, which the displayed factor cancels.

Consequently $H_{j-1}(X)\cong H_{v+j-2}(C(V,V))$. For $j>1$ this group is zero. For $j=1$ its dimension is at most one, so the reduced group is zero in this case as well.
\end{proof}

\section*{Use of AI}

I initiated and directed this research, set its priorities and requested adversarial reviews and formal verification. Throughout the paper I have relied on AI reviews and the formal proofs checked by Lean for my assessment of the mathematics. No human has independently checked the mathematical proofs.

OpenAI Codex agents formulated the main results, developed the arguments, searched the literature, drafted the manuscript and formalized the main results in Lean. Anthropic Claude Fable 5.2 reviewed and rewrote an earlier draft, including the second proof in Section~\ref{sec:lower}, the spanning-tree application and the discussion of coloops in Remark~\ref{rem:intersect}. A subsequent review by the same model prompted further checks of the homology argument and the references. A small-case observation in that review led Codex agents to develop Proposition~\ref{prop:alt}. They also revised the manuscript and supplied the proof in Appendix~\ref{sec:appendix}. Three further Codex agents reviewed the revised paper for mathematical errors and missing credit. Their reports led to more precise comparisons with earlier work and additional arguments about graph products and alternation bounds. The final revision used GPT-6. Earlier model versions were not fully recorded.

\end{document}